\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\IfFileExists{bookmark.sty}{\usepackage{bookmark}}{\usepackage{hyperref}}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Censorship from a causal ceiling: no singularity forms, and the maximal density is visible only below one cutoff length},
  pdfauthor={Jay Thrussell},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{Censorship from a causal ceiling: no singularity forms, and the
maximal density is visible only below one cutoff length}
\author{Jay Thrussell\thanks{Independent researcher. Correspondence: jaythrussell@gmail.com.}}
\date{November 2026}

\begin{document}
\maketitle
\begin{abstract}
In a base where gravity is induced by one field with stiffness
\(\sigma\) and a ceiling on its slope, the field's kernel
\(K = \sigma\delta + T\) must stay positive for the measure to exist.
That caps every energy density below \(\sigma\), and every principal
tension too. The kernel does not cap pressure, but causal matter has
\(p \le \rho\), since its sound cannot outrun light, so every principal
stress lies between \(-\sigma\) and \(\sigma\), the Ricci curvature is
bounded, and in spherical symmetry no curvature at all diverges. With
\(\sigma = 9/4\) and \(\Lambda^2 = 6\pi\) in Planck units, a ball of
areal radius \(R\) at the ceiling density has \(2M/R = (\Lambda R)^2\).
It is inside its own horizon as soon as \(R \ge 1/\Lambda\), and a ball
of mean density \(\bar\rho\) is inside its horizon once
\(R \ge \sqrt{\sigma/\bar\rho}/\Lambda\). The cutoff length, the horizon
radius of a ceiling-density ball and the tension's Hubble radius are the
same length.

We run general relativity's textbook counterexample to censorship, the
marginally bound dust cloud of Eardley, Smarr and Christodoulou, through
the ceiling. In general relativity a small cloud's central singularity
is globally naked. Run through the ceiling, the dust's centre meets
\(\rho = \sigma\) at \(t^* = t_c(0)(1 - \sqrt{\rho_c/\sigma})\), before
the would-be crash, while every shell is untrapped. There the measure,
and with it the Lorentzian picture, ends; nothing diverges, and the
crash never forms. A light ray leaving the centre then crosses matter at
the ceiling density only within a tenth of a cutoff length, and escapes.
So the maximal density is visible, but only in a region smaller than one
cutoff length. Penrose's conjecture permits singularities if they are
clothed; the base has none, and clothes everything that is both dense
and large.
\end{abstract}

\emph{This paper: Zenodo DOI
\href{https://doi.org/10.5281/zenodo.24322839}{10.5281/zenodo.24322839},
with its verification script (test 615) and run log. Appendix V indexes
every displayed result against the check that verifies it and discloses
the use of AI systems. The author's other work is archived at concept
DOI
\href{https://doi.org/10.5281/zenodo.21264118}{10.5281/zenodo.21264118}.}

\hypertarget{introduction}{%
\subsection{1. Introduction}\label{introduction}}

\textbf{What is known.} The singularity theorems (Hawking and Penrose
1970) say singularities form under general conditions. Penrose's cosmic
censorship conjecture says they are hidden behind horizons (Penrose
1969). Marginally bound Lemaître--Tolman--Bondi dust with a smooth
central density profile forms a central singularity that is naked,
locally and, for small clouds, globally (Eardley and Smarr 1979;
Christodoulou 1984; Joshi 2007). Thorne's hoop conjecture says a mass
\(M\) forms a horizon when compressed into a region whose circumference
in every direction is below \(4\pi M\) (Thorne 1972).

\textbf{What is new.} The base restricts the solutions in two ways:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  no energy density reaches \(\sigma\), because the measure that induces
  the metric stops existing there, and with causal matter no stress or
  curvature diverges either (Proposition 2.1, Corollary 2.1);
\item
  any region at or near the ceiling density that is larger than one
  cutoff length is inside its own horizon (Proposition 2.2).
\end{enumerate}

So no singularity forms, and the only visible approach to maximal
density is below one cutoff length (Section 3).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-caps-and-the-horizon}{%
\subsection{2. The caps and the
horizon}\label{the-caps-and-the-horizon}}

We work in Planck units, \(G = c = 1\), where \(\sigma = \tfrac94\) and
\(\Lambda = \sqrt{6\pi}\). With matter present, the corrugation's
operator is \(-\partial_i(K^{ij}\partial_j)\) with the kernel
\(K = \sigma\delta + T\), and this is \(-\sqrt g\,\Delta_g\) exactly for
the one metric with \(\sqrt g\,g^{ij} = K^{ij}\), that is
\(g = (\det K)^{1/2}K^{-1}\). Matter does not add a term to the
operator: it defines the metric the corrugation propagates on.

\textbf{Proposition 2.1 (the caps).} \emph{With matter stress \(T\), the
induced metric is that of the kernel \(K = \sigma\delta + T\), so the
measure exists only while \(K > 0\). With the advance stiffness
\(\sigma - \rho\) and the leaf stiffnesses \(\sigma + t_i\) for the
principal stresses \(t_i\), this requires}
\[\rho < \sigma, \qquad -t_i < \sigma.\] \emph{Pressure is not capped;
tension is. For a gauge field \((E^2 + B^2)/2 < \sigma\).} \emph{(test
615 P1)}

The cap acts on the total stress, so it covers every field on the leaf
without a second regulator. It leaves \(G\) unchanged at first order in
the stress; the medium shifts it at second order, by
\(-(\rho + p)^2/8\sigma^2\), which is exactly zero for vacuum energy
{[}W1{]}.

\textbf{Corollary 2.1 (pressure and curvature).} \emph{Causal matter
with \(\rho \ge 0\) has \(p \le \rho\): its sound speed is at most
\(c\), the limit of the four-speed budget, so \(dp/d\rho \le 1\) from
\(p = 0\) at \(\rho = 0\). With Proposition 2.1, every principal stress
lies between \(-\sigma\) and \(\sigma\), so the Ricci curvature, fixed
by the stress through Einstein's equation, is bounded. In spherical
symmetry the rest of the curvature, the Weyl part, is set by the
stresses and the mean density inside each sphere,
\(m/R^3 = \tfrac{4\pi}3\bar\rho\), which is below
\(\tfrac{4\pi}3\sigma\) as well. For the collapsing dust of Section 3
the Kretschmann scalar is exactly}
\[R_{abcd}R^{abcd} = 48\Big(\frac m{R^3}\Big)^2 - 128\pi\rho\,\frac m{R^3} + 192\pi^2\rho^2 \;<\; 192\pi^2\sigma^2 .\]
\emph{The form is positive definite, so on \(0 \le \rho < \sigma\),
\(0 \le m/R^3 < \tfrac{4\pi}3\sigma\) its supremum is at a corner,
\(192\pi^2\sigma^2\), approached as \(\rho \to \sigma\) with
\(m/R^3 \to 0\). So no curvature diverges.} \emph{(P6, P7)}

\textbf{Proposition 2.2 (Ceiling--Flamm).} \emph{A ball of areal radius
\(R\) and mean density \(\bar\rho\) has
\(2M/R = \tfrac{8\pi}3\bar\rho R^2\). At
\(\bar\rho = \sigma = \tfrac94\) this is \((\Lambda R)^2\) with
\(\Lambda^2 = 6\pi\). So the ball is inside its own horizon iff
\(R \ge 1/\Lambda\), and a ball of mean density \(\bar\rho\) iff
\(R \ge \sqrt{\sigma/\bar\rho}/\Lambda\). The tension's Hubble rate,
\(H^2 = 8\pi\sigma/3\), is \(\Lambda^2\).} \emph{(P2)}

A sphere with \(2M/R \ge 1\) is trapped, and a trapped sphere lies
inside the event horizon (Hawking and Ellis 1973, §9.2); ``inside its
own horizon'' is meant in that sense.

Three lengths coincide: the cutoff length, the horizon radius of a ball
at the ceiling density, and the tension's Hubble radius. A visible
region at the ceiling density is smaller than the resolution of the
measure.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{general-relativitys-counterexample-through-the-ceiling}{%
\subsection{3. General relativity's counterexample, through the
ceiling}\label{general-relativitys-counterexample-through-the-ceiling}}

Take marginally bound dust,
\(R(t, r)^{3/2} = r^{3/2} - \tfrac32\sqrt{2M(r)}\,t\), with
\(\rho_0(r) = \rho_c(1 - r^2/L^2)\) and
\(M(r) = 4\pi\int_0^r\rho_0r'^2dr'\). Shell \(r\) crashes at
\(t_c(r) = \sqrt{2r^3/9M(r)}\), and its apparent horizon forms at
\(t_c(r) - 4M(r)/3\) \emph{(P3, symbolic)}.

\textbf{In general relativity.} For \(L = 1\):

\begin{itemize}
\tightlist
\item
  a small cloud (\(\rho_c = 0.01\), boundary \(r_b = 0.8\)) has every
  shell's apparent horizon after the central crash
  \(t_c(0) = 1/\sqrt{6\pi\rho_c} = 2.303\), and its central singularity
  is globally naked (Christodoulou 1984);
\item
  a large cloud (\(\rho_c = 0.2\), \(r_b = 0.9\)) traps its outer shell
  at \(0.300\), before \(t_c(0) = 0.515\), so its singularity is
  covered. \emph{(P3)}
\end{itemize}

\textbf{Proposition 3.1 (in the base).} \emph{Run as in general
relativity, the dust's central density is \(1/6\pi(t_c(0) - t)^2\), so
it meets the ceiling at}
\[t^* = t_c(0)\Big(1 - \sqrt{\rho_c/\sigma}\Big) < t_c(0).\] \emph{In
the small cloud \(t^* = 2.150\), and at \(t^*\) every shell is
untrapped: \(\max_r2M/R = 0.081\).} \emph{(P4)}

So the ceiling is met with no sphere trapped, and the singularity at
\(t_c(0)\) never forms.

\textbf{What is at the ceiling.} There is no singularity there. The
metric is induced by the measure, and its Lorentzian form exists only as
the measure's reconstruction {[}W4{]}; the measure exists only while
\(K = \sigma\delta + T > 0\), that is, for \(\rho < \sigma\)
(Proposition 2.1). At \(t^*\) general relativity's dust meets that cap.
In the base the density stays below \(\sigma\) and nothing diverges.
There is no state with \(\rho \ge \sigma\), so there is no reconstructed
Lorentzian spacetime there in which a worldline could end. What is there
is the leaf in flat \(E^4\), and what it does at the ceiling belongs to
the kernel, not to the dust equations.

\textbf{What is visible.} The outgoing radial light ray from the centre
at \(t^*\), traced on general relativity's dust, measures the region
that would be at or above the ceiling density while it is visible: the
ray leaves it at an areal radius of \(0.022\), a tenth of the cutoff
length \(1/\Lambda = 0.23\). It then runs untrapped to the cloud's edge,
with \(2M/R \le 0.115\) all the way, and reaches the edge before that
shell's apparent horizon forms, so it escapes into the exterior (P5).
What is visible at the ceiling density is therefore below the measure's
resolution, as Proposition 2.2 requires: a larger region at that density
is inside its own horizon.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{scope}{%
\subsection{4. Scope}\label{scope}}

\begin{itemize}
\tightlist
\item
  The caps and the bound on the stresses hold in general. The bound on
  the Weyl part of the curvature, Proposition 2.2 and the collapse are
  proved in spherical symmetry. Beyond it, the mean-density form of
  Proposition 2.2 becomes a hoop statement, Thorne's hoop conjecture in
  the base's form. That is left open.
\item
  The caps are Planck-scale. How a flow approaches them is not derived.
\item
  The black-hole case, where the ceiling is reached inside a horizon, is
  treated in {[}W3{]}.
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{summary}{%
\subsection{5. Summary}\label{summary}}

The base forbids singularities by construction: the kernel that induces
the metric must stay positive, which caps density and tension below
\(\sigma\). Its one length makes every dense, large region trapped: a
ball at the ceiling density is inside its horizon once it is larger than
one cutoff length. General relativity's naked-singularity dust cloud
reaches the ceiling first, at a visible point, in a region smaller than
the measure can resolve. Penrose's conjecture permits singularities if
they are clothed; the base has none to clothe.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{appendix-v.-verification-index-and-disclosure}{%
\subsection{Appendix V. Verification index and
disclosure}\label{appendix-v.-verification-index-and-disclosure}}

\textbf{Script.} \texttt{test\_615\_censorship\_ceiling.py} (Python 3,
sympy, numpy, scipy, mpmath), 7 checks, all pass. Its docstring
registers each check before the run. The run log is
\texttt{RUN\_LOG.txt}.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
result
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
check
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Proposition 2.1 & P1 \\
Corollary 2.1 & P6; the supremum, P7 (exact) \\
Proposition 2.2 & P2; the trapped-surface theorem cited (Hawking and
Ellis 1973) \\
§3, general relativity & P3; global nakedness cited (Christodoulou
1984) \\
Proposition 3.1 and the light ray & P4, P5 \\
matter and \(G\) & cited: {[}W1{]} \\
\end{longtable}

\textbf{Disclosure.} Large-language-model systems (Anthropic's Claude)
were used, under the author's direction, to derive and check results,
search the literature, draft the paper and write and run the
verification script. Independent reviews by ChatGPT (OpenAI) and Gemini
(Google) were checked against the scripts, and the points that held were
applied. Every claim is gated by the script here or is a cited result.
All errors remain the author's.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{references}{%
\subsection{References}\label{references}}

\begin{itemize}
\tightlist
\item
  D. Christodoulou, \emph{Violation of cosmic censorship in the
  gravitational collapse of a dust cloud}, Commun. Math. Phys. 93 (1984)
  171--195.
\item
  D. M. Eardley and L. Smarr, \emph{Time functions in numerical
  relativity: marginally bound dust collapse}, Phys. Rev.~D 19 (1979)
  2239--2259.
\item
  S. W. Hawking and G. F. R. Ellis, \emph{The Large Scale Structure of
  Space-Time}, Cambridge University Press, 1973.
\item
  S. W. Hawking and R. Penrose, \emph{The singularities of gravitational
  collapse and cosmology}, Proc. R. Soc. Lond. A 314 (1970) 529--548.
\item
  P. S. Joshi, \emph{Gravitational Collapse and Spacetime
  Singularities}, Cambridge University Press, 2007.
\item
  R. Penrose, \emph{Gravitational collapse: the role of general
  relativity}, Riv. Nuovo Cim. 1 (1969) 252--276.
\item
  K. S. Thorne, \emph{Nonspherical gravitational collapse: a short
  review}, in \emph{Magic without Magic}, ed.~J. R. Klauder, Freeman,
  1972.
\end{itemize}

\textbf{Companion papers.} By the same author (2026), deposited at
Zenodo:

\begin{itemize}
\tightlist
\item
  {[}W1{]} \emph{Induced gravity from one field and one wall: Newton's
  constant, the tension and the least stiffness on a stack of round
  three-spheres}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322831}{10.5281/zenodo.24322831}.
\item
  {[}W3{]} \emph{No remnants: the end of evaporation at a causal
  ceiling, and what follows for cobordism, global symmetries and weak
  gravity}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322843}{10.5281/zenodo.24322843}.
\item
  {[}W4{]} \emph{Time from reconstruction: a timeless flat four-space,
  one advancing hypersurface, and the Lorentzian world it reconstructs}.
  Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322833}{10.5281/zenodo.24322833}.
\end{itemize}

\end{document}